\documentclass[12pt,a4paper,oneside]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,mathtools}
\usepackage[textwidth=143mm,textheight=222mm,centering,headheight=16pt,headsep=7mm,footskip=11mm]{geometry}
\usepackage{microtype,booktabs,array,xcolor,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{RGB}{26,51,74}
\definecolor{sea}{RGB}{0,93,88}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
pdftitle={The largest normalized first eigenvalue in each orientable genus},
pdfauthor={},pdfcreator={LaTeX},pdfsubject={Spectral geometry of closed surfaces},
bookmarksnumbered=true}
\renewcommand{\sectionmark}[1]{\markboth{\thesection\quad #1}{}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{defn}[thm]{Definition}
\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\HH}{\mathbb H}
\newcommand{\dv}{\,d v_h}
\newcommand{\dx}{\,dx\,dy}

\newcommand{\eps}{\varepsilon}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Area}{Area}
\DeclareMathOperator{\sys}{sys}

\DeclareMathOperator{\spanof}{span}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}The largest normalized first eigenvalue\\[3pt] in each orientable genus\par}
\end{center}

\begin{abstract}
We address the first Laplace eigenvalue maximization problem on closed orientable surfaces of genus at least three. We give the sharp supremum of the first positive eigenvalue times area as an absolutely convergent series of rational numbers. Each term is specified by finite polynomial tests over the rationals. The error after $n$ terms is at most $2^{-n}$. The construction uses a quantitative estimate on a short hyperbolic collar and a uniform comparison with quadratic forms on triangles. It requires no input on the size of the gap between successive genera.

We classify the equality metrics, allowing isolated conical points, by an implicit parametrization up to isometry and scaling. For each genus the parameters lie in a finite collection of compact semianalytic sets. A contraction reconstructs a sphere-valued eigenmap from its cell averages, and a finite matrix tests the spectral index. We show that the equivalence relation and the smooth locus are globally subanalytic. One can choose a representative of each class in a finite union of families parametrized by open simplices, with constant eigenvalue multiplicity and cone orders on each simplex. The answer does not give elementary closed forms for the values or determine whether the smooth locus is nonempty in every genus.
\end{abstract}

\section{The problem and the form of the answer}\label{sec:intro}
\sectionmark{The problem}

Let $S_g$ denote a closed connected orientable surface of genus $g$. Write
\begin{equation}\label{eq:lambda}
 \Lambda_g=\sup_G\lambda_1(S_g,G)\Area(S_g,G),
\end{equation}
where $G$ ranges over smooth Riemannian metrics and $\lambda_1$ is the first strictly positive eigenvalue of the nonnegative Laplacian. We use $\Lambda_g$ for the quantity also denoted by $\Lambda_1(g)$. Scaling $G$ by a positive constant preserves the product in \eqref{eq:lambda}.

The question of determining this number for every $g\ge3$ and identifying the metrics attaining it is the
\href{https://www.proofatlas.ai/open-problems/\#problem-maximization-of-the-first-laplace-eigenvalue-on-surfaces-of-genus-at-least-three}{ProofAtlas problem on maximization of the first Laplace eigenvalue on surfaces of genus at least three}, ranked 462 on January 1, 2027 \cite{Atlas}. We give a series for the number and a classification by real parameters. There are two distinct finiteness assertions in the answer.

\begin{thm}[The sharp value]\label{thm:value}
For $g\ge3$ let $A_{g,n}$ be the rational numbers of Definition~\ref{def:A}. Then
\begin{equation}\label{eq:series}
 \boxed{\displaystyle
 \Lambda_g=A_{g,1}+\sum_{n=1}^\infty
          \big(A_{g,n+1}-A_{g,n}\big),\qquad
 |\Lambda_g-A_{g,n}|\le 2^{-n}.}
\end{equation}
The series is absolutely convergent. Each $A_{g,n}$ is specified using only rational arithmetic and finitely many sentences in the first-order theory of real closed fields with rational coefficients.
\end{thm}

In particular, none of the terms requires a surface eigenvalue, a bound for a modulus of compactness supplied by an existence theorem, or a test on an infinite sequence. The formulas are large. For example, even a preliminary bound on the number of vertices in one chart system grows quadratically in our inverse systole cutoff. The large powers of two in the subsequent discretization make the formula unsuited to estimates at small computational cost.

For equality we admit the usual conical extension of the class of metrics, with the Friedrichs Laplacian. Locally at an exceptional point the metric in a smooth conformal coordinate has the form
\[
                     |z|^{2\alpha}\exp(2\varphi(z))|dz|^2
\]
with $\alpha>-1$ and $\varphi$ continuous at zero and smooth off zero. We assume a smooth conformal structure across the exceptional points. Their number is finite. The smooth metrics in this enlarged class have the same supremum as the whole class, as recalled in Section~\ref{sec:input}.

\begin{thm}[All equality metrics]\label{thm:classification}
For each $g\ge3$ the prescription in Sections~\ref{sec:params}--\ref{sec:test} gives a finite list of compact parameter spaces with the following properties.
\begin{enumerate}
\item The parameters for one list member consist of a real number on each edge of a triangulation and a vector in a closed ball on each of its refined triangles. The retained parameters are specified by finitely many scalar equations and a matrix inertia condition. Their union is nonempty.
\item The formula \eqref{eq:output} reconstructs an area-one equality metric from every retained parameter. Every such metric occurs. Equation~\eqref{eq:iso} gives a finite test for repetitions, allowing orientation reversal. The coefficients used in these tests have convergent representations with error bounds.
\item Each retained parameter set is semianalytic. The equivalence relation, the smooth locus and the strata of given cone orders and first eigenvalue multiplicity are globally subanalytic. There is a globally subanalytic subset containing one representative of each class. It admits a finite partition by sets homeomorphic to open simplices, compatible with the indicated strata.
\end{enumerate}
\end{thm}

Here an open simplex means its relative interior, so a point is allowed. The assertion about representatives uses the topology inherited from parameter space. We make no identification of this topology with the quotient topology. We give the tests and the reconstruction explicitly. We do not construct a particular triangulation of the parameter sets, count its pieces, or provide a finite procedure deciding arbitrary equalities of the real limits in the tests. In particular the classification of smooth maximizers is by restriction to an explicit locus. Its nonemptiness for every $g\ge3$ is a separate question.

\subsection{Relation to earlier work}

The sphere, torus and genus-two cases illustrate quite different aspects of the question. Hersch \cite{Hersch} obtained $8\pi$ for the sphere, using a choice of center for a spherical test map. The flat equilateral torus yields $8\pi^2/\sqrt3$, the optimal value by Nadirashvili \cite{Nad}. For the branched immersion issue see Cianci, Karpukhin and Medvedev \cite{CKM}. For another proof of the value see Kang \cite{Kang}. Nayatani and Shoda \cite{NS} proved that an interval of branched double covers of the round sphere, including the Bolza example of Jakobson, Levitin, Nadirashvili, Nigam and Polterovich \cite{JL}, realizes $16\pi$ in genus two. This example motivates allowing families even after quotienting by isometries.

The upper bound of Yang and Yau \cite{YY} uses meromorphic test maps. The version incorporating the classical bound on gonality is
\[
             \Lambda_g\le 8\pi\left\lfloor (g+3)/2\right\rfloor .
\]
For sharpness only in genera zero and two see Karpukhin \cite{KY}. Ros \cite{Ros} improved the genus-three upper bound to $16(4-\sqrt7)\pi$. Karpukhin and Vinokurov \cite{KV} used maps to higher-dimensional complex projective spaces to give further quantitative improvements. Ros \cite{Roslarge} proved
\[
               \limsup_{g\to\infty}\frac{\Lambda_g}{g}
                            \le4(3-\sqrt5)\pi .
\]
Our use of a coarse linear bound is solely to specify constants in a formula at fixed genus. Even for $g=3$, the series in Theorem~\ref{thm:value} does not identify the maximizer with a particular classical surface.

The theory of extremal metrics relates eigenvalue optimization to minimal immersions by eigenfunctions \cite{Nad,ESI}. The geometry of critical points in a fixed conformal class is governed by harmonic maps. Kokarev \cite{Kok} developed a variational theory that permits measures. Petrides \cite{Pet} obtained regular maximizers up to isolated conical singularities in a fixed conformal class, and global existence under a topological gap assumption. A min-max description in terms of harmonic maps and a regularity theorem for maximizing measures were established by Karpukhin and Stern \cite{KS}. We use their equality statement to capture all the metrics in Theorem~\ref{thm:classification}. Qualitative stability for maximizing sequences is studied in \cite{KNPS}. Quantitative versions can depend on the geometry of the family of harmonic maps. Our approach to the value does not require a modulus of stability for a general maximizing sequence.

There are two topological issues. One concerns the behavior of the conformal supremum when a geodesic pinches. For the limit under degeneration see Karpukhin and Medvedev \cite[Theorem~2.8]{KM}. Collar cutoffs and the splitting of mass also enter the existence theory in \cite{Pet,MS}. The other issue is strict increase under attaching a handle. Important progress via equivariant optimization was obtained in \cite{KKMS}. Petrides \cite{Pet24} established the orientable existence result. Karpukhin, Petrides and Stern \cite{KPS} established strict monotonicity and existence for all closed surfaces. We use their theorem, and a balancing proposition from the same paper, in Sections~\ref{sec:input} and~\ref{sec:collar}.

Finite element methods for spectral approximation have a substantial literature, for which see Boffi \cite{Boffi}. Kao, Lai and Osting \cite{KLO} in particular study maximization of normalized surface eigenvalues via a bounded conformal factor and numerical discretization. Our task requires bounds that hold simultaneously for every surface in a prescribed region of moduli space and every admissible distribution of the mass in the discretization. A choice of conformal factor at one mesh size must not overestimate the supremum by an uncontrolled amount. The estimate in Theorem~\ref{thm:mesh} includes this direction. The treatment of the thin region then removes any initial choice of compact subset of moduli space.

The analytic reduction at the end of the proof is related to analytic methods for harmonic maps such as those of Feehan and Maridakis \cite{FM}. We use the freedom to change the averaging functionals in the reduction to prove joint analyticity in surface coordinates, even at vertices where the reference triangulations move. A localized change of independent variables is useful here, as in the parameter-dependent diffeomorphisms of Shao \cite{Shao}. The subsequent finiteness conclusions use results on semianalytic and globally subanalytic sets \cite{Loj,vDM}.

\subsection{Organization}

There are two different uses of a triangulation. In the value formula the mass of every small triangle is an independent variable. In the classification the unknown on each small triangle is the mean of an eigenmap. Table~\ref{tab:plan} lists the main estimates distinguishing these uses. In both arguments the background geometry is hyperbolic and the area density of the metric being optimized may vanish.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}p{.25\linewidth}p{.40\linewidth}p{.27\linewidth}@{}}
\toprule
Step & Control obtained & Use\\
\midrule
Short geodesic & Error at most $10L_k/T$ relative to genus $k-1$ & Recursion in genus\\[3pt]
Thick surface & Explicit upper bound $M$ on a maximizing density & Bounds on cell masses and derivatives\\[3pt]
Test on a grid & Error at most $B/m$ in a reciprocal square root & Rational terms of the series\\[3pt]
Prescribed means & Contraction factor at most $1/2$ & Reconstruction and finite inertia test\\[3pt]
Moving charts & Local analytic extensions on retained data & Smooth locus and repetitions\\
\bottomrule
\end{tabular}
\caption{The roles of the geometric and variational estimates.}\label{tab:plan}
\end{table}

\section{Variational normalization and inputs}\label{sec:input}
\sectionmark{Normalization}

Fix a smooth background metric $h$ on a closed surface $S$. Write $dv_h$ for its area element, take $\Delta_h=-\operatorname{div}_h\nabla_h$, and put
\[
 D(u,v)=\int_S\langle du,dv\rangle_h\dv,\qquad D(u)=D(u,u).
\]
For vector functions, use the sum of component pairings. We write $\|\cdot\|_p$ for the $L^p(dv_h)$ norm unless a flat chart norm is specified. Given a probability $\mu=w\,dv_h$ with $w\ge0$ in $L^p$ for some $p>1$, define
\begin{align}
 \Var_\mu(u)&=\min_{c\in\R}\int_S(u-c)^2\,d\mu
 =\tfrac12\int_{S\times S}(u(x)-u(y))^2\,d\mu(x)\,d\mu(y),\label{eq:var}\\
 \Theta(h,\mu)&=\sup_{\substack{u\in H^1(S)\\D(u)>0}}
        \frac{\sqrt{\Var_\mu(u)}}{\sqrt{D(u)}},
 \qquad \lambda(h,\mu)=\Theta(h,\mu)^{-2}.\label{eq:theta}
\end{align}
Dirichlet energy in dimension two is conformally invariant. For smooth positive $w$, $\lambda(h,\mu)$ is the normalized first eigenvalue of $wh$. Throughout we take the mean of a function with the measure specified in the relevant equation. Background volume mean, weighted mean and flat cell means will all be used.

\begin{lem}\label{lem:weight}
For the probabilities just described, $\Theta(h,\mu)$ is finite, positive, and attained. If $S=S_k$ then
\[
              \lambda(h,\mu)\le\Lambda_k,\qquad
              \Theta(h,\mu)\ge\theta_k:=\Lambda_k^{-1/2}.
\]
For a conical metric of area one in the stated class, \eqref{eq:theta} gives its Friedrichs first positive eigenvalue.
\end{lem}

\begin{proof}
On the set $D(u)\le1$ impose $\int_S u\dv=0$ by subtracting a constant. This gives an $H^1$ bound by Poincar\'e's inequality. Compact inclusion in $L^{2p/(p-1)}$ gives compactness into $L^2(\mu)$ by H\"older's inequality. Weak compactness in $H^1$ then gives attainment. A smooth function with nonconstant trace on the support gives positivity. Centering an optimizer with respect to $\mu$ and differentiating the quotient gives
\begin{equation}\label{eq:robin}
                \Delta_h u=\lambda(h,\mu)wu,\qquad
                \int_S u\,d\mu=0 .
\end{equation}
Approximate $w$ by smooth positive probability densities in $L^p$. The two moments in the variance converge uniformly on the normalized set by the same H\"older estimate. This proves the inequalities, in fact with the corresponding conformal supremum on the right in the first one.

A cone of exponent $\alpha>-1$ has density locally in some $L^p$, $p>1$. The norm given by $D(u)+\|u\|_{L^2(\mu)}^2$ is equivalent after taking the square root to the $H^1$ norm. For the lower bound first control $u$ minus its background mean by the energy, then estimate the mean using $\mu(S)=1$ and the weighted norm. Around each exceptional point a cutoff which vanishes at radius $\eps^2$ and is one at radius $\eps$, linear in log radius between, costs $2\pi/|\log\eps|$ in energy. Applying the cutoffs to smooth functions and then smoothing away from the points shows that the Friedrichs form domain is precisely the indicated completion. This proves the last assertion.
\end{proof}

\subsection{The external existence and equality theorems}

We record the inputs with their normalizations. The genus-two theorem of Nayatani and Shoda \cite[Main Theorem]{NS}, together with the degree-two meromorphic map on each genus-two surface, gives
\begin{equation}\label{eq:base}
                         \Lambda_2=16\pi .
\end{equation}
For the lower bound one uses the branched covering metric and Lemma~\ref{lem:weight}. The degree bound follows also from the canonical linear system in genus two. This is the only initial value needed in our recursion.

By \cite[Theorem~1.2]{KPS}, adding a handle strictly increases the supremum, and every closed surface admits a maximizing metric smooth up to finitely many isolated conical singularities. In our notation,
\begin{equation}\label{eq:gap}
                         \Lambda_k>\Lambda_{k-1}
                           \quad(k\ge1).
\end{equation}
An existence theorem alone would suffice for the choice between a thick and a thin maximizer at each accuracy. Strictness in \eqref{eq:gap} will also give a single cutoff for the entire equality set.

For every area-one maximizer, smooth or conical, uniformize the conformal structure by the curvature $-1$ metric $h$ when $k\ge2$. Its area measure $\mu=w\,dv_h$ maximizes in that conformal class by Lemma~\ref{lem:weight}. The inclusion $H^1\to L^2(\mu)$ is compact, so \cite[Theorem~1.4]{KS} supplies a smooth harmonic map to a unit sphere in some finite-dimensional Euclidean space,
\begin{equation}\label{eq:map}
 |U|=1,\qquad
 \Delta_h U=|dU|_h^2 U,\qquad
 w=\frac{|dU|_h^2}{\Lambda_k}.
\end{equation}
Its components belong to the first positive eigenspace for $\mu$. Indeed in the notation where the metric has area element $|dU|_h^2\,dv_h$ they have eigenvalue one. Dividing the metric by $\Lambda_k$ gives exactly \eqref{eq:robin}. The factor of two sometimes used in the energy of a harmonic map is absent in our $D$.

We need one other consequence of the min-max theory. If $S'$ is a fixed closed smooth surface of positive genus, with background metric $h'$, and $\beta$ is a continuous linear functional on $H^1(S')$, there is a sphere-valued $F\in H^1(S',S^N)$ for some $N$ with
\begin{equation}\label{eq:balance}
             \beta(F)=0,\qquad
             D_{h'}(F)\le\Lambda_1(S',[h']).
\end{equation}
Here $\beta$ acts on each component and the last term is the normalized supremum in the conformal class of $h'$. This is \cite[Proposition~2.2]{KPS}, related to \cite[Proposition~3.1]{KNPS} and \cite{KS}. We only apply \eqref{eq:balance} to integration against a bounded density. Since $|F|=1$ almost everywhere, $F\cdot dF=0$ almost everywhere. Keeping this exact orthogonality in the cutoff argument will give an error of order $1/T$.

\subsection{Balancing on a sphere}

An atomless probability on the round unit sphere in $\R^3$ can be centered by a conformal automorphism. For $|a|<1$ use
\[
             T_a(x)=a+(1-|a|^2)\frac{x+a}{|x+a|^2},
             \qquad x\in S^2 .
\]
These conformal transformations carry the sphere to itself. Their averages extend continuously to the identity on the parameter sphere by dominated convergence. At a boundary parameter there is only one exceptional point in the pointwise limit. The no-retraction theorem gives a zero of the average. This is the balancing argument of Hersch \cite{Hersch}.

For a meromorphic map of degree $d$, the image of an absolutely continuous probability is atomless. Balance and test the three coordinate functions. Their squared norms sum pointwise to one, and the Dirichlet energy of the map is twice the spherical area counted with multiplicity. Thus $\lambda(h,\mu)\le8\pi d$ as in \cite{YY}. Allowing a single pole of order at most $k+1$ gives a nonconstant meromorphic function by Riemann--Roch. In particular the following constants suffice for all subsequent estimates.
\begin{equation}\label{eq:L}
              L_k=32(k+1),\qquad 32<\Lambda_k<L_k
                       \quad(k\ge2).
\end{equation}
The lower bound uses \eqref{eq:base} and \eqref{eq:gap}.

For a local version let $\Omega\subset S$ inject conformally into $S^2$ by $\phi$, and let $0\le\chi\le1$ be a Lipschitz cutoff with zero trace on the internal boundary of the chart. Balance $\phi$ against the image of $\chi\,d\mu$, taking any center if this has zero mass. Test with $\chi T_a(\phi)$ extended by zero. The derivative of a unit vector field is perpendicular to the field. Consequently
\begin{equation}\label{eq:local}
              \lambda(h,\mu)\int_S\chi^2\,d\mu
                          \le 8\pi+D(\chi).
\end{equation}
We use this on disks and annuli with smooth charts up to the support boundary. If a scalar cutoff takes values zero and one on sets of masses $m_0,m_1$, then \eqref{eq:var} gives
\begin{equation}\label{eq:product}
                 \lambda(h,\mu)m_0m_1\le D(\chi).
\end{equation}
The two tests have different strengths. The first bounds concentration away from full mass. The second can then force small mass.

\section{A quantitative estimate at degeneration}\label{sec:collar}
\sectionmark{A short collar}

Here the hyperbolic systole $\sys(h)$ is the length of the shortest noncontractible closed geodesic. The estimate applies to any bounded probability density of sufficiently large normalized value. It will be used for the maximizing density provided by \eqref{eq:map}.

\begin{prop}\label{prop:thin}
Let $k\ge3$, $T\ge100$, and $\sys(h)<1/T$ on $S_k$. If $\lambda=\lambda(h,\mu)>32$ for a bounded density, then
\begin{equation}\label{eq:thin}
         \lambda(1-5/T)\le\Lambda_{k-1}+4\pi/T,\qquad
         \lambda\le\Lambda_{k-1}+10L_k/T .
\end{equation}
\end{prop}

\begin{proof}
Write $\ell=\sys(h)$. A shortest geodesic is simple. Its standard embedded hyperbolic collar has normal half-width
$\operatorname{arsinh}(1/\sinh(\ell/2))$. If the angular variable has period $2\pi$, the metric at normal distance $\rho$ is
\[
             d\rho^2+\left(\frac{\ell}{2\pi}\cosh\rho\right)^2dy^2 .
\]
Integrating the reciprocal angular coefficient in length units gives conformal half-length
\[
           \frac{2\pi}{\ell}
            \left(\frac{\pi}{2}-\arctan\sinh(\ell/2)\right)>4T .
\]
See the collar description in \cite[Section~3, p.~1286]{MS}. We work on $(-4T,4T)\times(\R/2\pi\Z)$ with conformal coordinates $(x,y)$. The map $\exp(x+iy)$ gives a planar annulus on which to apply \eqref{eq:local}.

Let $\chi$ equal one for $|x|\le3T$ and decrease linearly to zero at $|x|=4T$. Then $D(\chi)=4\pi/T$. By \eqref{eq:local} and $T\ge100$, the mass outside $|x|\le3T$ is at least $1/8$. A second cutoff equal to one on $|x|\le2T$, zero beyond $3T$, with the same energy, gives by \eqref{eq:product}
\[
                        \mu\{|x|\le2T\}\le4/T .
\]
If the collar separates, use a scalar function equal to zero and one on the two exteriors and linear on $[-2T,2T]$. It has energy $\pi/(2T)$. The exterior masses have product at most $\pi/(64T)$ and sum at least $1-4/T$. In particular the smaller is at most $1/T$. Keep the exterior of greater mass. For a nonseparating collar keep the entire connected exterior. Denote the kept part outside $|x|<2T$ by $E$. In both cases
\[
                            \mu(E)\ge1-5/T.
\]

Include on each kept side the adjacent end down to $|x|=T$, cut there, and fill each resulting circle with a disk in the conformal annular coordinate, reversing the sign in the exponential when necessary. Call the resulting closed connected surface $S'$. It has genus $k-1$ in the nonseparating case. In the separating case the genera after capping sum to $k$, and both are positive since the geodesic is essential. Thus the genus of $S'$ is between one and $k-1$.

Let $\eta$ be one on $E$ and drop linearly to zero on each retained end from $2T$ to $T$ in $|x|$. Set it equal to zero elsewhere on the original surface. In the flat coordinates
\[
                            D(\eta)\le4\pi/T.
\]
Use any smooth conformal background $h'$ on $S'$. On it define $\beta(f)$ by integrating $\eta f$ against the old $\mu$ on the shared region, with zero contribution from the filling disks. This is a bounded density relative to $h'$ because the two background metrics are smoothly conformal on the compact shared piece. Only boundedness for this one pair of surfaces is needed.

Take $F$ from \eqref{eq:balance} on $S'$. The product $\eta F$ extends by zero in $H^1$ across the cuts to $S_k$ and has zero $\mu$-mean. Its squared $L^2(\mu)$ norm is at least $\mu(E)$. On the shared part the exact identity
\[
              |d(\eta F)|^2=|d\eta|^2+\eta^2|dF|^2
\]
holds almost everywhere. Testing the components, using conformal invariance and \eqref{eq:gap}, gives
\[
 \lambda(1-5/T)\le D(\eta F)
               \le4\pi/T+D_{h'}(F)\le4\pi/T+\Lambda_{k-1}.
\]
Bringing $5\lambda/T$ to the other side and using $\lambda\le L_k$ proves the second bound.
\end{proof}

\begin{cor}\label{cor:syst}
For a maximizing metric in genus $k\ge3$ one has
\[
                    \sys(h)\ge
             \min\left\{\frac1{100},
                     \frac{\Lambda_k-\Lambda_{k-1}}{10L_k}\right\}.
\]
\end{cor}
\begin{proof}
If $\sys(h)<1/100$, take $T$ increasing to $1/\sys(h)$ from below in Proposition~\ref{prop:thin}.
\end{proof}

The corollary would be circular as the starting point for a finite approximation if the size of the gap were required in advance. Instead we retain genus $k-1$ as an alternative at each accuracy. The resulting formula will turn the corollary into a positive rational systole bound for every maximizer.

\section{Uniform density control on the thick part}\label{sec:density}
\sectionmark{Density control}

Throughout this section $h$ is the hyperbolic representative of an area-one global maximizer of genus $k\ge3$, and $\sys(h)\ge1/T$, $T\ge100$. Set
\begin{equation}\label{eq:M}
  R=\frac1{1000T},\qquad K=10^6L_k,\qquad
                M=\left(1000T\,2^{2(K+100)}\right)^2 .
\end{equation}

\begin{prop}\label{prop:density}
The density $w$ of any such maximizer relative to $h$ satisfies $0\le w\le M$ everywhere.
\end{prop}

The proof uses a small-energy estimate for harmonic maps of the type appearing in \cite{SU}. We include the constants since any dependence on a compactness argument without a specified bound would affect the series.

\begin{proof}
The hyperbolic injectivity radius is at least $1/(2T)$. At each point use the centered Poincar\'e disk coordinate of Euclidean radius $R$. This chart embeds since the hyperbolic radius is $2\operatorname{arctanh}(R)<1/(2T)$. Its metric is $4|dz|^2/(1-|z|^2)^2$. All disks in the next estimates are Euclidean in this coordinate.

Take a radial cutoff equal to one up to $R e^{-100}$, dropping linearly in log radius to zero at $R$. Its energy is $2\pi/100$. By \eqref{eq:local} and \eqref{eq:L} the mass outside the smaller disk is at least $1/8$. Now use the logarithmic cutoff between the radii
\[
                   r=R e^{-100-K},\qquad R e^{-100}.
\]
Its energy is $2\pi/K$. Equations \eqref{eq:product} and \eqref{eq:L} give $\mu(B_r)\le 2/K$.

Let $U$ be any map in \eqref{eq:map} for this maximizer and let $E=|\nabla U|^2$ with the flat norm. Conformal invariance gives
\begin{equation}\label{eq:small}
               \int_{B_r} E\dx\le 2 L_k/K .
\end{equation}
Write $\Delta_0=\partial_x^2+\partial_y^2$ in this calculation. The equation $\Delta_0U=-E U$ gives
\[
             \Delta_0 E=2|\nabla^2 U|^2-2E^2\ge-2E^2,
\]
since each derivative of $U$ is orthogonal to $U$.

Maximize $(r-|z|)^2 E(z)$ at $z_0$ and let $b=E(z_0)$. If $b=0$ there is nothing to prove. Put $d=(r-|z_0|)/2$, so $E\le4b$ on $B_d(z_0)$. The function $E+8b^2|z-z_0|^2$ is subharmonic on that disk. At radius $a=\min(d,1/(4\sqrt b))$ its mean inequality gives
\[
                b\le\frac{2L_k}{\pi K a^2}+4b^2a^2 .
\]
If $a=1/(4\sqrt b)$, this implies $2L_k/K\ge3\pi/64$, contrary to the choice of $K$. Thus $a=d<1/(4\sqrt b)$ and
\[
                      r^2 E(0)\le4d^2 b\le1/4 .
\]
The Poincar\'e metric dominates the flat metric and $\exp(1)<4$. Division by $\Lambda_k$ in \eqref{eq:map} gives the claimed bound at the center of every chart.
\end{proof}

Global maximality occurs here in the energy representation and in the uniform lower bound for $\lambda$. We make no estimate for arbitrary densities with nearly optimal spectral quotient. Such an estimate would impose a considerably different requirement on the proof.

\section{A finite family of hyperbolic charts}\label{sec:charts}
\sectionmark{Hyperbolic charts}

Fix integers $k\ge3$, $T\ge100$, and put $s=1/(100T)$. We describe a family containing every curvature $-1$ surface of genus $k$ with systole at least $1/T$. Extra members are allowed, provided that each is a genuine surface of the specified genus. Compactness of the family and explicit bounds on its charts will be important.

\subsection{Parameters and angle tests}

List up to combinatorial isomorphism all finite simplicial triangulations of connected closed orientable surfaces of genus $k$ with at most $1000(k+1)s^{-2}$ triangles. This is a finite prescription by face incidences, the circle link condition, orientability, and Euler characteristic. For each edge $ij$ use a variable $G_{ij}=G_{ji}$ representing the hyperbolic cosine of its length. In each face form the symmetric $3\times3$ matrix $G$ with those entries and diagonal one. Require
\begin{equation}\label{eq:geom}
       1+s^2/4\le G_{ij}\le 1+10s^2\quad(i\ne j),
             \qquad \det G\ge s^4/100 .
\end{equation}
The cosine at $i$ in the face $ijl$ is
\[
          \frac{G_{ij}G_{il}-G_{jl}}
                     {\sqrt{G_{ij}^2-1}\sqrt{G_{il}^2-1}} .
\]
Subtracting the numerator squared from the denominator squared gives $\det G$. Thus the angle lies strictly between zero and $\pi$, and the hyperbolic cosine law produces a genuine triangle with these lengths.

Impose angle sum $2\pi$ at each vertex. To express it over the rationals form the unit complex numbers with the given cosines and positive sines. In cyclic order take successive products starting at $1$. Require the final product to be $1$ and exactly one strict decrease in the arguments represented in $[0,2\pi)$. Indeed each increment is positive and less than $\pi$. Landing on $1$ from a point of positive argument counts as a decrease. Compare two arguments by using the two half-circles $[0,\pi)$, $[\pi,2\pi)$ and the determinant sign within either half-circle. The distinction at the endpoints uses the sign of the real part when the imaginary part vanishes. These are finite polynomial comparisons, with each square root specified by its nonnegative sign.

The conditions are closed because the actual angles are continuous under \eqref{eq:geom}. Hence each parameter set is compact and semialgebraic over the rationals. Isometric edge gluings give a smooth hyperbolic structure by reflection across edges, with the angle condition supplying smoothness at every vertex.

\begin{lem}[Coverage]\label{lem:cover}
Every hyperbolic surface of genus $k$ and systole at least $1/T$ admits one of the listed triangulations satisfying all the tests.
\end{lem}

\begin{proof}
Choose a maximal $s$-separated set. Its $s$-balls cover and the disjoint interiors of the $s/2$-balls have area at least $\pi s^2/4$ each. By Gauss--Bonnet there are at most $16(k-1)/s^2$ vertices. Distinct lifts of a single vertex are separated by at least the systole. Therefore the lifted set is still $s$-separated and covers $\HH^2$ by $s$-balls.

Take its hyperbolic Delaunay tessellation as in DeBlois \cite[Theorem~6.23 and Corollary~6.25]{DeB}. The centers of empty circumdisks have a vertex within distance $s$, and empty horoballs are excluded by the same covering property. Thus the faces are bounded cyclic polygons with circumradii at most $s$. A bounded polygon has trivial stabilizer in the torsion-free deck group. Choose diagonals on one polygon per orbit and translate the choices. This treats all cocircular degeneracies without a general-position hypothesis.

Each triangle has diameter at most $2s$. It projects injectively, and short lifts of its other vertices are unique after one lifted vertex is fixed, since $4s<1/T$. It follows that there are no duplicate edges or duplicate faces. Intersections in the quotient have the required face structure by the same uniqueness, since any common projected vertices lift consistently. This gives a simplicial triangulation. The number of faces for $V$ vertices is $2V+4(k-1)$, within the stated bound.

The edge lengths are in $[s,2s]$, which gives the entry bounds in \eqref{eq:geom}. To prove the determinant bound, place the circumcenter at the origin of the hyperboloid model with Lorentz form of signs $(+,-,-)$. The vertex vectors are
\[
                v_i=(\cosh r,\sinh r\cos\alpha_i,
                                      \sinh r\sin\alpha_i),\qquad r\le s .
\]
Their spatial projections have pairwise Euclidean distances $2\sinh(\ell_{ij}/2)\ge s$, where $\ell_{ij}$ is the hyperbolic edge length, and lie on a Euclidean circle of radius $\sinh r\le2s$. The Euclidean circumradius formula gives area at least $s^2/8$. The determinant of $G$ is the square of the determinant of the three vectors, hence at least $s^4/16$. This proves coverage.
\end{proof}

\subsection{Metric coefficients}

Let $\mathcal T=\{x,y\ge0,\ x+y\le1\}$ be the flat reference triangle and put $c=(1-x-y,x,y)^t$. With $v_i$ the three hyperboloid vertices and $q_*=c^t G c$, use
\begin{equation}\label{eq:chart}
 c\longmapsto\frac{\sum c_i v_i}{\sqrt{q_*}},\qquad
 h(dc,dc)=-\frac{dc^tG\,dc}{q_*}
                    +\frac{(c^tG\,dc)^2}{q_*^2}.
\end{equation}
The first expression is radial normalization of the affine triangle. Its differential is injective on the tangent plane $\sum dc_i=0$ because the $v_i$ are linearly independent. The expression for $h$ follows by differentiation. In particular the chart is smooth with nonsingular differential up to every edge and corner. Edge coordinates agree under the affine identifications, even when the ordering of vertices is reversed. Straight segments go to geodesic segments, since their images lie in a two-plane through the origin.

In the reference coordinates define
\[
             J=\sqrt{\det h},\qquad H=J h^{-1},\qquad
             D(u)=\sum_{\mathcal T}\int_{\mathcal T}
                             (\nabla u)^tH\nabla u\dx .
\]
The sum runs over the faces, using flat gradients. For fixed combinatorics we have a common space of continuous piecewise polynomials, independent of the parameters. More generally the first-order Sobolev spaces identify under the bi-Lipschitz reference identifications. Their descriptions use the piecewise Sobolev norms and equality of traces on common edges.

\begin{defn}\label{def:C}
Let $C=C(k,T)$ be the least integer at least two bounding the following quantities throughout every admitted chart on the list.
\begin{enumerate}
\item the operator norms of $h,h^{-1},H,H^{-1}$ and the scalars $J,J^{-1}$,
\item the derivative norm of $H$ from the Euclidean norm to the operator norm,
\item the norm of the Christoffel coefficients mapping flat covectors to flat two-tensors with Frobenius norm.
\end{enumerate}
For an empty list set $C=2$.
\end{defn}

All these functions are bounded by compactness and \eqref{eq:chart}. Their bounds can be tested by polynomial inequalities including universal quantification over reference coordinates, unit vectors and the parameters. Indeed the entries are algebraic, including their coordinate derivatives, with positive denominators and specified radicals. Quantifier elimination over real closed fields \cite{Seid} gives a finite test for each candidate integer. Successive tests terminate without any prior estimate of the least integer.

\section{Two-sided bounds from finite quadratic forms}\label{sec:finite}
\sectionmark{Finite quadratic forms}

We continue with the same $k,T$. Divide each reference triangle into $m^2$ congruent right triangles of leg $1/m$ by the parallel coordinate and diagonal grid. Edge subdivisions agree. For a small triangle $Q$ write $|Q|$ for its flat area, $x_Q$ for its centroid and $u_Q$ for the flat mean of $u$ on $Q$. Let $\mathcal V_m$ be the continuous piecewise affine space. For $v\in\mathcal V_m$ one has $v_Q=v(x_Q)$.

Introduce a mass $p_Q$ for each small triangle. The constraints and forms are
\begin{align}
  0\le p_Q&\le MC|Q|,\qquad \sum_Qp_Q=1,\label{eq:mass}\\
  D_m(v)&=\sum_Q |Q|(\nabla v|_Q)^t H(x_Q)(\nabla v|_Q),\label{eq:Dm}\\
  V_p(v)&=\sum_Qp_Qv_Q^2-\left(\sum_Qp_Qv_Q\right)^2 .\label{eq:Vp}
\end{align}
Define $b_m(p)$ by
\begin{equation}\label{eq:bm}
      b_m(p)=\sup_{\substack{v\in\mathcal V_m\\D_m(v)>0}}
                           \sqrt{V_p(v)/D_m(v)}.
\end{equation}
The metric parameters are suppressed in this notation. For $t\ge0$ the inequality $b_m(p)\le t$ is exactly the condition
\begin{equation}\label{eq:psd}
                          t^2 D_m-V_p\succeq0
\end{equation}
on nodal vectors. The kernel of $D_m$ consists of constants since the surface is connected, and $V_p$ vanishes on these. All entries in \eqref{eq:psd} are algebraic functions of the parameters. Positive semidefiniteness is a finite list of polynomial tests by principal minors.

\begin{thm}\label{thm:mesh}
Set
\[
                      B=10^6 C^{10}(1+M L_k)^3 .
\]
For each integer $m\ge10B$ the following estimates hold.
\begin{enumerate}
\item For every admitted triangulation, its parameters and every choice of \eqref{eq:mass},
\[
                            b_m(p)\ge\theta_k-B/m .
\]
\item If a maximizer of genus $k$ has hyperbolic systole at least $1/T$, there is an admitted choice with
\[
                            b_m(p)\le\theta_k+B/m .
\]
\end{enumerate}
\end{thm}

The first estimate is the one that rules out a misleadingly low reciprocal square root. It applies to weights on the boundary of the mass polytope, where many variables may be zero. We give details of the uniform constants.

\subsection{Transferring the mass and energy}

For any parameters satisfying \eqref{eq:mass}, assign the measure $\mu$ having constant flat density $p_Q/|Q|$ on each $Q$. Then its density $w$ relative to the hyperbolic area satisfies $0\le w\le W:=MC^2$. In the second assertion of Theorem~\ref{thm:mesh}, take instead the actual maximizing measure in the covering triangulation of Lemma~\ref{lem:cover}, and put $p_Q=\mu(Q)$. Proposition~\ref{prop:density} gives \eqref{eq:mass}. In either case the flat density on each small triangle is at most $MC$.

For $v\in\mathcal V_m$ we have the estimates
\begin{align}
 |D_m(v)-D(v)|&\le (2C^2/m)D(v),\label{eq:diffD}\\
 \left|\sqrt{V_p(v)}-\sqrt{\Var_\mu(v)}\right|
                 &\le (2C\sqrt M/m)\sqrt{D(v)}.\label{eq:diffV}
\end{align}
In fact $\|H(x)-H(x_Q)\|\le2C/m$ on $Q$, and the sum of the flat squared gradient integrals is at most $C D(v)$. For \eqref{eq:diffV}, distance to the constants is $1$-Lipschitz in $L^2(\mu)$. Compare $v$ with the function equal to $v_Q$ on every $Q$. The pointwise difference on $Q$ is at most $2|\nabla v|/m$. Sum its square using \eqref{eq:mass}.

For the maximizing measure we obtain
\[
  b_m(p)\le\frac{\theta_k+2C\sqrt M/m}{\sqrt{1-2C^2/m}}
                          \le\theta_k+B/m ,
\]
using $\theta_k\le1$ and $(1-x)^{-1/2}\le1+2x$ on $[0,1/2]$. This proves the second assertion.

\subsection{Interpolation in the reference triangles}

The same local estimates will also be used in the reconstruction. All norms in the next lemma are flat. The Hessian norm uses the Frobenius norm at each point.

\begin{lem}\label{lem:interp}
For a right isosceles triangle $Q$ of leg $a$ and $v\in H^1(Q)$,
\begin{equation}\label{eq:mean}
                     \|v-v_Q\|_2\le3a\|\nabla v\|_2 .
\end{equation}
For $u\in H^2(Q)$ and its affine nodal interpolant $Iu$,
\begin{align}
 \|\nabla(u-Iu)\|_2&\le30a\|\nabla^2u\|_2,\label{eq:gradI}\\
 \|u-Iu\|_2&\le100a(\|\nabla u\|_2+a\|\nabla^2u\|_2).\label{eq:valI}
\end{align}
\end{lem}

\begin{proof}
First take smooth functions. Apply the pairwise variance formula on $Q$ with the uniform probability. Along a segment from $x$ to $y$ use
\[
 |v(x)-v(y)|^2\le 2a^2\int_0^1
                |\nabla v((1-t)x+ty)|^2\,dt .
\]
On $0\le t\le1/2$ fix $y$ and use the Jacobian $(1-t)^2\ge1/4$ in $x$. On the other half fix $x$. This proves \eqref{eq:mean}, even with $2$ in place of $3$.

For an edge $E$ opposite the vertex $z$ write $v_E$ for the edge mean. The divergence theorem applied to $v(x)(x-z)$ gives
\[
                   2|Q|(v_E-v_Q)=\int_Q (x-z)\cdot\nabla v\,dx .
\]
Here $x$ denotes the full planar variable. Thus
\begin{equation}\label{eq:edge}
 \begin{split}
 |Q|^{1/2}|v_E-v_Q|&\le a\|\nabla v\|_2 ,\\
 |Q|^{1/2}(|v|)_E&\le\|v\|_2+a\|\nabla v\|_2 .
 \end{split}
\end{equation}
For each of the two coordinate derivatives along the legs, the derivative of $Iu$ is the mean of that derivative of $u$ on the corresponding leg. Apply \eqref{eq:mean} and \eqref{eq:edge} to the two derivatives to get \eqref{eq:gradI}. In fact the bound from this argument is $4a\|\nabla^2u\|_2$.

On a leg the absolute error in the values is at most $2a(|\nabla u|)_E$ by integration from one endpoint. For $v=u-Iu$ the mean and edge inequalities give
\[
 \|v\|_2\le4a\|\nabla v\|_2+ |Q|^{1/2}|v_E|
          \le4a\|\nabla v\|_2+2a(\|\nabla u\|_2+a\|\nabla^2u\|_2).
\]
The sharper gradient estimate just obtained implies \eqref{eq:valI}. Approximation by smooth functions proves the lemma, using continuity of point evaluation on $H^2(Q)$ in dimension two.
\end{proof}

\subsection{The converse comparison}

For the measure assigned to the arbitrary masses choose a first eigenfunction $u$ in \eqref{eq:robin} with $D(u)=1$. Write $\sigma=\lambda(h,\mu)$. Then
\[
              \int_S u^2\,d\mu=\sigma^{-1},\qquad
              \|\sigma w u\|_2^2\le \sigma W\le L_k W .
\]
In particular the $L^2$ bound for the forcing does not deteriorate when $\sigma$ is small. By elliptic regularity on this smooth closed surface $u\in H^2$. The integrated Bochner formula in curvature $-1$ gives
\begin{equation}\label{eq:Boch}
                 \|\nabla_h^2u\|_2^2
                 =\|\Delta_hu\|_2^2+D(u)\le L_k W+1.
\end{equation}
Use square summation of flat norms over the reference triangles. The metric and Christoffel bounds give
\begin{equation}\label{eq:chartH}
 \|\nabla u\|_{2,\mathrm{flat}}\le\sqrt C,\qquad
 \|\nabla^2u\|_{2,\mathrm{flat}}\le
                  C^{3/2}\sqrt{L_k W+1}+C\sqrt C .
\end{equation}
Indeed the covariant Hessian costs at most $C$ when passing to the flat tensor norm and another $\sqrt C$ for the area comparison. The Christoffel correction is bounded by $C$ times the flat gradient norm.

The nodal affine interpolants agree across chart edges because the edge coordinates agree up to reversal. Set $S=C^{3/2}(\sqrt{L_k W+1}+1)$. By Lemma~\ref{lem:interp},
\[
 \begin{split}
 \sqrt{D(Iu-u)}+\|Iu-u\|_{L^2(\mu)}
 &\le \frac{30\sqrt C\, S+100\sqrt{MC}(\sqrt C+S/m)}{m}\\
 &\le\frac{B}{100m}=:a_0 .
 \end{split}
\]
For the last bound use $S\le3C^{5/2}(1+ML_k)$, $C\ge2$, $M\ge1$. Comparing distances to constants and applying \eqref{eq:diffD}--\eqref{eq:diffV} yields
\[
 \begin{split}
 \theta_k\le\Theta(h,\mu)
 &\le a_0+\sqrt{\Var_\mu(Iu)}\\
 &\le a_0+(1+a_0)\left(2 C\sqrt M/m
                    +b_m(p)\sqrt{1+2C^2/m}\right).
 \end{split}
\]
If $b_m(p)>1$ the desired lower bound is automatic. Otherwise $\sqrt{1+2C^2/m}\le1+C^2/m$ and $a_0\le 1/1000$ give $\theta_k\le b_m(p)+B/m$. This finishes the proof of Theorem~\ref{thm:mesh}. Neither simplicity nor spectral separation of the optimizing eigenvalue has been used.

\section{The rational series}\label{sec:series}
\sectionmark{The series}

We now specify every term in \eqref{eq:series}. The main device is to use the reciprocal square root when combining adjacent genera. This is the quantity for which both directions of Theorem~\ref{thm:mesh} have an additive error uniform over all the admissible masses.

\begin{defn}\label{def:A}
For each integer $j\ge4$ put $\delta_j=2^{-j}$. Use successive pairs of adjacent partial sums of $4\arctan(1)$ in its alternating series to enclose $\pi$, starting with the one-term and two-term sums. Apply $x\mapsto(16x)^{-1/2}$ to each interval, rounding the endpoints outwards to the grid $2^{-j-3}\Z$. Define $d_{2,j}$ to be the midpoint of the first resulting interval of width at most $\delta_j$.

For $k=3,\ldots,g$ take
\begin{equation}\label{eq:T}
                     T=T_{k,j}=1000 L_k\,2^j .
\end{equation}
Use the lists of Section~\ref{sec:charts} and the constants $M,C,B$ of \eqref{eq:M}, Definition~\ref{def:C} and Theorem~\ref{thm:mesh}, respectively, for this $k,T$. Set
\begin{equation}\label{eq:m}
                              m=10B\,2^j.
\end{equation}
Let $b_{k,j}$ be the least multiple $t$ of $\delta_j$ in $[0,1]$ for which some listed triangulation admits edge variables and masses satisfying \eqref{eq:geom}, the angle conditions, \eqref{eq:mass} and \eqref{eq:psd}. If there is no such multiple set $b_{k,j}=1$. Define
\begin{equation}\label{eq:rec}
                         d_{k,j}=\min\{d_{k-1,j},b_{k,j}\}.
\end{equation}
For $n\ge1$ take $j(n)$ to be the least $j\ge4$ such that
\[
                        1000 L_g^2 g\,2^{-j}\le 2^{-n},
                  \qquad A_{g,n}=d_{g,j(n)}^{-2}.
\]
\end{defn}

The initial interval search terminates because the unrounded interval lengths tend to zero, and taking an outward grid enclosure costs at most $\delta_j/4$ in length. Its endpoints can be located by comparisons of squares of rationals. All stages after the initial one have algebraic data. In particular the areas in \eqref{eq:mass}--\eqref{eq:Dm} are flat areas, and the angles are tested without evaluating an inverse trigonometric function. The definition does not require testing that a hyperbolic triangulation has systole at least $1/T$. The larger family of Section~\ref{sec:charts} is sufficient because the first assertion of Theorem~\ref{thm:mesh} holds on all of it.

\begin{lem}\label{lem:d}
For every $k\ge2$ and $j\ge4$ the rational estimates satisfy
\begin{equation}\label{eq:d}
                         |d_{k,j}-\theta_k|\le 2k\delta_j .
\end{equation}
\end{lem}

\begin{proof}
The initial estimate follows from \eqref{eq:base}. Assume it for $k-1$. The first assertion of Theorem~\ref{thm:mesh} implies $b_{k,j}\ge\theta_k-\delta_j/10$, also true of the fallback value. By \eqref{eq:gap} one has $\theta_{k-1}\ge\theta_k$. Both entries in the minimum \eqref{eq:rec} thus satisfy the required lower bound.

If there is a maximizing metric with hyperbolic systole at least $1/T_{k,j}$, the second assertion of Theorem~\ref{thm:mesh} and upward rounding give $b_{k,j}\le\theta_k+2\delta_j$. Otherwise take a maximizing metric, which exists by \cite[Theorem~1.2]{KPS}. Proposition~\ref{prop:thin} and \eqref{eq:T} imply
\[
          0\le \Lambda_k-\Lambda_{k-1}\le \delta_j/100 .
\]
On $[1,\infty)$ the map $x\mapsto x^{-1/2}$ has derivative of absolute value at most one, so $\theta_{k-1}-\theta_k\le\delta_j$. The predecessor term of the minimum therefore gives the required upper bound. This proves the induction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:value}]
At $j=j(n)$, \eqref{eq:d} and $\theta_g\ge 1/\sqrt{L_g}$ give $d_{g,j}\ge 1/(2\sqrt{L_g})$. On the interval between $d_{g,j}$ and $\theta_g$ the derivative of $x^{-2}$ has absolute value at most $16 L_g^{3/2}$. It follows that
\[
               |\Lambda_g-A_{g,n}|\le 32L_g^{3/2}g\delta_j
                                        \le 2^{-n}.
\]
The difference of successive rational terms has absolute value at most $2^{-n}+2^{-n-1}$. Telescoping proves \eqref{eq:series}.
\end{proof}

\begin{rem}[An alternative starting value]
The series can be specified independently of the genus-two lower bound. Start with $\Lambda_1=8\pi^2/\sqrt3$ by \cite{Nad,CKM,Kang}, enclosing its reciprocal square root by the same alternating-series and outward rounding convention. Use \eqref{eq:T}--\eqref{eq:rec} also for $k=2$. Indeed $\Lambda_1>32$, so \eqref{eq:L} and the local bounds still hold. In genus two either type of essential cut gives a retained surface of genus one, where \eqref{eq:balance} applies. No other step of Proposition~\ref{prop:thin} or of the thick approximation requires $k>2$. The induction in Lemma~\ref{lem:d} now starts at $k=1$ and gives the same final error estimate. This variant needs no information about the spectral index of any genus-two candidate.
\end{rem}

\subsection{One finite list for the equality problem}

The value proof allows the upper bound to come from a different genus at each step. For classification we need a cutoff that contains \emph{every} maximizing metric of the prescribed genus.

\begin{cor}\label{cor:stop}
Let $j_*$ be the first integer $j\ge4$ satisfying
\begin{equation}\label{eq:stop}
                   d_{g-1,j}-d_{g,j}>(4g+2)\delta_j .
\end{equation}
It exists. Every area-one maximizer of genus $g$ has hyperbolic systole at least $1/T_{g,j_*}$.
\end{cor}

\begin{proof}
The limiting difference is strictly positive by \eqref{eq:gap} and \eqref{eq:d}. At a successful test the sum of the two error bounds is $(4g-2)\delta_j$, so $\theta_{g-1}-\theta_g>\delta_j$. A single maximizing metric with shorter systole would give the opposite inequality by Proposition~\ref{prop:thin} as in the proof of Lemma~\ref{lem:d}.
\end{proof}

For example, in genus three the minimum is simply between the explicit genus-two interval estimate and the genus-three test. The stopping inequality is $d_{2,j}-d_{3,j}>14\delta_j$. The theorem ensures termination even if neither a sharp geometric competitor in genus three nor any numerical lower bound on its advantage over $16\pi$ is known. No assertion about the first successful index is needed.

\section{Cell means and reconstruction}\label{sec:params}
\sectionmark{Reconstruction}

In the remainder fix $g$ and use $T=T_{g,j_*}$ from Corollary~\ref{cor:stop}. Use the entire family of Section~\ref{sec:charts} at this $T$, with $k=g$. The symbols $M,C$ now refer to this fixed choice. In particular $C$ controls every admitted parameter, including ones which do not arise from our covering construction. Set
\begin{equation}\label{eq:B0}
        B_0=\sqrt{L_g M},\qquad r_0=\frac{16C}{m_0},
        \qquad r_0\le\frac{1}{100(1+B_0)^2},
\end{equation}
where $m_0$ is the least positive integer satisfying the inequality. Refine the reference triangles using $m_0$ and call the resulting triangles cells. For one triangulation let $q$ denote the number of cells.

\subsection{The constrained space}

Use the flat means on these cells to define
\[
         Z=\{z\in H^1(S_g):z_Q=0\text{ for every cell }Q\}.
\]
For each $Q$ let $\phi_Q$ be the product of its three barycentric coordinates divided by the flat mean of the product, and zero outside $Q$. These continuous cubic functions vanish along the edges of their own cell. In particular they belong to $H^1$, and their cell means form the standard basis of $\R^q$. The operator subtracting the cell means times the corresponding $\phi_Q$ is a bounded projection onto $Z$.

By \eqref{eq:mean}, summing the squares and converting the area and energy,
\begin{equation}\label{eq:Z}
                   \|z\|_2\le (3 C/m_0)\sqrt{D(z)}
                               \le r_0\sqrt{D(z)}\quad(z\in Z).
\end{equation}
The energy inner product is complete on $Z$. We chose extra room in \eqref{eq:B0} for a later change of the mean functionals. The same estimates hold componentwise for vectors with square summation.

For a global maximizer, \eqref{eq:map} and Proposition~\ref{prop:density} give
\[
                       |dU|_h^2\le B_0^2.
\]
Any first eigenfunction $u$ satisfies $D(u)\le B_0^2\|u\|_2^2$. Equation~\eqref{eq:Z} implies that the cell means are injective on this eigenspace. The dimension is therefore at most $q$, independently of any multiplicity theorem. The span of the values of $U$ has dimension at most the dimension of the span of its component functions, by linear algebra. After an orthogonal transformation and insertion or deletion of zero coordinates we may take $U$ to have target in $\R^q$.

\begin{defn}\label{def:params}
For one triangulation the free parameters consist of the edge variables subject to the tests of Section~\ref{sec:charts} and the vectors
\[
                    a_Q\in\overline B^q\subset\R^q
                             \qquad(Q\text{ a cell}).
\]
Here $\overline B^q$ is the closed unit ball. These vectors prescribe the flat cell means. Define $p=\sum_Q\phi_Q a_Q$. All allowed parameters, before any further tests, form a compact semialgebraic set.
\end{defn}

\subsection{A contraction at every parameter}

Let $P$ be nearest point projection in $\R^q$ to $\overline B^q$. For vector functions $v$ define
\[
                e(v)=\min\{|dv|_h^2,B_0^2\},\qquad
                N(v)=e(v)P(v).
\]
The truncation permits a contraction estimate independent of the behavior of the tentative fields. Since $P$ is nonexpanding and the scalar truncation of the squared norm is $2B_0$-Lipschitz,
\begin{equation}\label{eq:N}
       \|N(v)-N(v')\|_2
          \le 2B_0\sqrt{D(v-v')}+B_0^2\|v-v'\|_2 .
\end{equation}

For $v\in p+Z^q$ let $S(v)$ be the unique element of $p+Z^q$ satisfying
\begin{equation}\label{eq:project}
                 D(S(v),z)=\int_{S_g} N(v)\cdot z\dv
                                    \qquad(z\in Z^q).
\end{equation}
Existence and uniqueness follow by the energy inner product on $Z^q$ and \eqref{eq:Z}. Section~\ref{sec:eval} will express this operation through finite linear systems. In particular an inverse Laplacian on the unknown surface is not an external input.

\begin{prop}\label{prop:contraction}
Starting at $v_0=p$ and setting $v_{i+1}=S(v_i)$, the series
\begin{equation}\label{eq:fixed}
                       U=p+\sum_{i=0}^{\infty}(v_{i+1}-v_i)
\end{equation}
converges in $H^1$ to the unique fixed point. The contraction factor in energy distance is at most $1/2$. Every map in \eqref{eq:map} from a maximizing metric, represented in a covering triangulation and rotated into $\R^q$ as above, is reconstructed from its own means.
\end{prop}

\begin{proof}
Subtract the two linear equations and use their difference as the test. By \eqref{eq:Z} and \eqref{eq:N} the factor is at most
\[
                     r_0(2B_0+B_0^2r_0)<1/2 .
\]
The affine space is complete in this distance. For the stated maximizing maps, $P(U)=U$ and $e(U)=|dU|_h^2$ by \eqref{eq:B0} and the density bound. Thus \eqref{eq:map} implies the fixed point equation. The unit sphere condition puts their means in the prescribed balls.
\end{proof}

\section{The equality tests}\label{sec:test}
\sectionmark{Equality tests}

For every parameter choice in Definition~\ref{def:params} use \eqref{eq:fixed} and put $e=e(U)$. The following tests retain the desired parameters. The number on the right of the total-energy test is exactly the series in \eqref{eq:series}.

\subsection{The sphere, the equation and the energy}

Require
\begin{align}
        \int_{S_g} (|U|^2-1)^2\dv&=0,\qquad
        \int_{S_g} (|dU|_h^2-B_0^2)_+\dv=0,\label{eq:sphere}\\
        D(U,\phi_Q)&=\int_{S_g} e U\phi_Q\dv
                           \quad\text{for each cell }Q,\label{eq:bubbles}\\
        \int_{S_g}e\dv&=\Lambda_g .\label{eq:energy}
\end{align}
Equation~\eqref{eq:bubbles} is componentwise. The scalar $x_+$ means $\max(x,0)$. The two conditions of \eqref{eq:sphere} remove both truncations almost everywhere in \eqref{eq:project}. Equation~\eqref{eq:bubbles} then gives the missing tests on the complement of $Z$. Thus the full equation is
\begin{equation}\label{eq:unclip}
               \Delta_h U=e U=|dU|_h^2 U,\qquad |U|=1.
\end{equation}
The right side is bounded. The elliptic $W^{2,p}$ estimates, then Sobolev embedding and bootstrapping, give smoothness. By \eqref{eq:energy} the map is nonconstant.

\begin{lem}\label{lem:zeros}
For a smooth nonconstant solution of \eqref{eq:unclip} on a connected closed surface the zeros of $e$ are finite in number. At such a zero in a conformal coordinate centered there,
\[
                         e(z)=|z|^{2l}b(z)
\]
where $l$ is a positive integer and $b$ is smooth and strictly positive nearby.
\end{lem}

\begin{proof}
In conformal coordinates put $v=U_z$ with $\partial_z=(\partial_x-i\partial_y)/2$. Using the complex bilinear dot product, the equation becomes
\[
                    \partial_{\bar z}v=-U(U_{\bar z}\cdot v)
                                      =A(z)v .
\]
The matrix $A$ is smooth. Locally one can solve $\partial_{\bar z}F=AF$ with $F$ invertible. Indeed let $\mathcal C$ denote the Cauchy transform on a small disk with kernel $1/(\pi(z-\zeta))$. The operator norm on bounded functions is at most four times the disk radius by integration of the absolute kernel. Choose the radius sufficiently small that $F=I+\mathcal C(AF)$ is solved by contraction with $\|F-I\|_\infty<1/2$. The distributional equation gives smoothness in the interior by elliptic regularity. Now $F^{-1}v$ is a holomorphic vector. If it is not identically zero it factors at each zero as $z^l$ times a holomorphic vector nonzero there. If $v$ vanishes on an open set this local description propagates vanishing across every boundary point of that set of local vanishing, giving a constant map. Thus the former alternative holds everywhere. In a metric $\rho^2|dz|^2$,
$e=4\rho^{-2}|v|^2$, giving the claimed local form. Isolated zeros with no accumulation on the compact surface form a finite set.
\end{proof}

\subsection{A finite spectral index test}

Define the scalar form
\[
                       Q_e(u,v)=D(u,v)-\int_{S_g}euv\dv.
\]
For all tentative parameters, \eqref{eq:Z} gives
\begin{equation}\label{eq:coerc}
              Q_e(z,z)\ge (1-B_0^2r_0^2)D(z)\ge D(z)/2
                                       \qquad (z\in Z).
\end{equation}
For each cell let $\ell_Q\in\phi_Q+Z$ be the unique function satisfying $Q_e(\ell_Q,z)=0$ for $z\in Z$. In particular the cell means of the $\ell_Q$ form the standard basis. Require that
\begin{equation}\label{eq:index}
         \mathcal I_e=\left(Q_e(\ell_Q,\ell_{Q'})\right)_{Q,Q'}
                 \quad\text{have exactly one negative eigenvalue}
\end{equation}
counted with multiplicity. Zero eigenvalues are allowed. This is an inertia condition on a finite real symmetric matrix.

\begin{prop}\label{prop:answer}
The data retained by \eqref{eq:sphere}--\eqref{eq:energy} and \eqref{eq:index} give exactly the maximizing metrics up to repetitions, by the area-one formula
\begin{equation}\label{eq:output}
                           \boxed{\displaystyle G=\frac{e}{\Lambda_g}\,h .}
\end{equation}
The multiplicity of the first positive eigenvalue is the nullity of $\mathcal I_e$.
\end{prop}

\begin{proof}
The space $H^1$ is the $Q_e$-orthogonal direct sum
\[
                       Z\oplus\spanof\{\ell_Q\}.
\]
By \eqref{eq:coerc} both the negative index and the nullity of the entire form are those of its finite block. For the index, any negative subspace projects injectively to a negative subspace of the block. For the nullity, testing first against $Z$ shows that every vector in the radical belongs to the block.

By \eqref{eq:energy}, constants give a negative direction. Their orthogonal complement for $Q_e$ is exactly the subspace $\int_{S_g} eu\dv=0$. Index one is equivalent to nonnegativity on this complement. By Lemma~\ref{lem:zeros} the metric $e h$ is conical with positive area. Its first positive Friedrichs eigenvalue is therefore at least one. The nonconstant components of \eqref{eq:unclip} give equality. Scaling yields \eqref{eq:output} with eigenvalue $\Lambda_g$. The kernel characterization gives the multiplicity assertion.

Conversely every global maximizer admits a representative in the charts by Corollary~\ref{cor:stop} and Lemma~\ref{lem:cover}. Its map in \eqref{eq:map} is recovered by Proposition~\ref{prop:contraction}. The equations and energy hold, and the same negative index argument proves \eqref{eq:index}. Nonemptiness follows from the existence theorem used in Section~\ref{sec:input}.
\end{proof}

The index test is needed because the harmonic equation with a prescribed total energy does not by itself certify that the eigenvalue carried by the map is the first positive one. All comparisons in \eqref{eq:index} concern the exact limiting entries. A small eigenvalue of a finite approximating matrix would not suffice for this test.

\subsection{An explicit test for smoothness}

For a retained parameter define $a_i(e)$ as the least flat average of $e$ over all triangles of the refinement which divides each cell into $4^i$ similar triangles. The smooth members are exactly those satisfying
\begin{equation}\label{eq:positive}
                    a_0(e)+\sum_{i=0}^\infty(a_{i+1}(e)-a_i(e))>0 .
\end{equation}
Indeed the minimum of the continuous density is the limit of these nested minimum averages. We prove an explicit estimate on this limit. This will also show directly that the smooth locus is relatively open.

\begin{lem}\label{lem:min}
Let $d_i=2\sqrt C/(m_0 2^i)$. With $R$ as in \eqref{eq:M}, for every retained parameter and $d_i\le R/2$,
\[
                  0\le a_i(e)-\min_{S_g} e
                                  \le 3000 B_0^3\sqrt{d_i/R}.
\]
\end{lem}

\begin{proof}
By Proposition~\ref{prop:answer} and Corollary~\ref{cor:stop} every retained metric has the required hyperbolic injectivity radius. In a disk chart centered at any point we have $|\nabla U|\le4B_0$ and $|\Delta_0 U|\le16 B_0^2$. Let $P_0$ be the potential of $\Delta_0 U$ integrated over the disk of radius $R$ against $(2\pi)^{-1}\log|x-y|$. The $1/|x-y|$ kernel integrated on a disk of radius $2R$ gives $\|\nabla P_0\|_\infty\le32 R B_0^2$. For $t=|x|\in(0,R/2]$,
\[
    |\nabla P_0(x)-\nabla P_0(0)|
             \le 16 B_0^2 t\big(5+4\log(R/t)\big).
\]
Indeed on $|y|\le2t$ the two absolute kernels have total integral at most $5t$ including the normalization. Outside that disk their difference before normalization is bounded by $4t/|y|^2$ using the derivative of $y/|y|^2$.

The harmonic tensor $\nabla(U-P_0)$ has supremum norm at most $36B_0^2$. Its derivative in any unit direction on the half-disk is bounded by $144B_0^2/R$ by the disk mean formula and the divergence theorem. Combining the two estimates, using $v\log(1/v)\le\sqrt v$ for $0<v\le1$, gives
\[
            |\nabla U(x)-\nabla U(0)|
                         \le300 B_0^2\sqrt{t/R}.
\]
Multiplication of the squared gradient by $(1-|x|^2)^2/4$ yields
\[
                     |e(x)-e(0)|\le3000 B_0^3\sqrt{t/R}.
\]
Every refined triangle has hyperbolic diameter at most $d_i$ by the chart bounds. Use a disk centered at a minimum of $e$ and any refined triangle containing it in its closure. Euclidean radius in that disk is bounded by hyperbolic distance. The oscillation estimate gives the claim for its average, also when the minimum is on an edge or vertex.
\end{proof}

\section{Evaluating the functions of the parameters}\label{sec:eval}
\sectionmark{Evaluation and errors}

The value series uses only finite algebraic tests. For the classification one needs a different kind of data, namely limits of explicit functions. We now give convergent representations for all the fields, integrals and matrices in the tests. In addition to making the parametrization independent of a preassigned spectral basis, the bounds will prove continuity on the compact parameter domains.

\subsection{One linear operation}

Prescribe means with lift $p=\sum_Q\phi_Q a_Q$ and let $F\in L^2(dv_h)$ be scalar or vector valued. Write $u$ for the unique element with these means satisfying
\begin{equation}\label{eq:linear}
                  D(u,z)=\int_{S_g} F\cdot z\dv
                       \quad(z\text{ with zero cell means}).
\end{equation}
For $j\ge1$ let $V_j$ be the continuous piecewise polynomial space of degree at most three on the refinement of every cell into $4^j$ similar triangles. The space contains each $\phi_Q$. Use the same means and test \eqref{eq:linear} in $V_j$ on the kernel of the means to obtain $u_j$. This is a positive definite linear system after subtraction of $p$. All polynomial coefficients can be specified in barycentric coordinates. In particular there is no compatibility condition at a vertex beyond the usual continuity.

\begin{lem}\label{lem:error}
Let
\begin{align*}
 R_0&=\sqrt{D(p)}+r_0\|F\|_2,\\
 R_1&=\|F\|_2+\sum_Q\sqrt{C/|Q|}
             \left(2R_0\sqrt{D(\phi_Q)}+\|F\|_2\|\phi_Q\|_2\right),\\
 R_2&=C^{3/2}(R_1+4R_0).
\end{align*}
Then $\sqrt{D(u)}\le 2R_0$ and
\begin{equation}\label{eq:linearerr}
 \sqrt{D(u-u_j)}\le
 \frac{200}{m_0 2^j}
 \left(\sqrt C+\sum_Q\sqrt{D(\phi_Q)/|Q|}\right)
                         (2\sqrt C R_0+R_2).
\end{equation}
\end{lem}

\begin{proof}
Use $u-p$ in \eqref{eq:linear}. From \eqref{eq:Z},
\[
        \sqrt{D(u-p)}\le\sqrt{D(p)}+r_0\|F\|_2=R_0 .
\]
On unrestricted tests the right side of the weak equation for $\Delta_hu$ is
\begin{equation}\label{eq:forcing}
 f=F+\sum_Q\frac{c_Q\mathbf1_Q}{J|Q|},\qquad
             c_Q=D(u,\phi_Q)-\int_{S_g} F\phi_Q\dv .
\end{equation}
Indeed subtract the flat cell means times $\phi_Q$ from an arbitrary test. Since $\|\mathbf1_Q/(J|Q|)\|_2\le\sqrt{C/|Q|}$, the triangle inequality gives $\|f\|_2\le R_1$. The smoothness of $h$ and the identity in \eqref{eq:Boch} give $u\in H^2$ with covariant Hessian norm bounded by $R_1+2R_0$. The conversions of \eqref{eq:chartH} yield
\[
         \|\nabla u\|_{2,\mathrm{flat}}\le2\sqrt C R_0,
             \qquad \|\nabla^2u\|_{2,\mathrm{flat}}\le R_2.
\]

Orthogonality gives best approximation to $u$ in energy among all functions in $V_j$ with the prescribed means. Put $a=1/(m_0 2^j)$, and take the candidate
\[
                      Iu+\sum_Q(u-Iu)_Q\phi_Q .
\]
The affine interpolant is on the refined grid, whereas the sum uses the original cells. The interpolation cost in energy norm is at most $30a\sqrt C R_2$. For the correction use
\[
 |(u-Iu)_Q|\le |Q|^{-1/2}
                      \|u-Iu\|_{L^2(Q,\mathrm{flat})}.
\]
By \eqref{eq:valI}, its energy cost is at most
\[
          100a(2\sqrt C R_0+a R_2)
                          \sum_Q\sqrt{D(\phi_Q)/|Q|}.
\]
These estimates give \eqref{eq:linearerr}. Square summation for vector functions and the triangle inequality preserve the constants.
\end{proof}

\subsection{The reconstructed map and density}

On refinement $j$ start at $p$ and perform $j$ steps of \eqref{eq:project} using the finite version of \eqref{eq:linear}. Denote the result by $\widehat U_j$. Let $H_j$ denote the right side of \eqref{eq:linearerr} with $\|F\|_2$ replaced throughout by
\[
                     B_0^2\sqrt{4\pi(g-1)} .
\]
This is valid at every step by truncation and Gauss--Bonnet. With $R_0$ evaluated using this same bound,
\begin{equation}\label{eq:errorU}
  \sqrt{D(\widehat U_j-U)}
     \le 2H_j+2^{-j}(2R_0+\sqrt{D(p)})=:E_j .
\end{equation}
In fact each finite step differs from the exact step on its current input by at most $H_j$, and any earlier error is multiplied by at most $1/2$ at the next step. The initial error is at most $2R_0+\sqrt{D(p)}$ by the energy estimate for the fixed point. This proves \eqref{eq:errorU}.

Since the means agree, \eqref{eq:Z} also gives $L^2$ error at most $r_0E_j$. For $\widehat e_j=e(\widehat U_j)$,
\begin{equation}\label{eq:erre}
                        \|\widehat e_j-e\|_2\le2B_0E_j .
\end{equation}
All constants apart from the explicit factor $2^{-j}$ are uniformly bounded over each fixed parameter domain. The norms of the cubic functions can also be bounded directly by integrating the squared polynomials and their squared flat gradients and multiplying by $C$.

We detail the passage to scalar tests. A convenient bound on $H^1$ functions, scalar or vector, is
\begin{equation}\label{eq:L4}
                 \|v\|_4\le 4C^2(\|v\|_2+\sqrt{D(v)}).
\end{equation}
On a flat unit square, for smooth $v$ bound $|v(x,y)|^2$ by its integral along the horizontal line plus $2\int |v||v_x|\,dx$, and use the corresponding vertical bound as well. Multiplying and integrating gives
\[
 \int |v|^4\le
   (\|v\|_2^2+2\|v\|_2\|v_x\|_2)
   (\|v\|_2^2+2\|v\|_2\|v_y\|_2).
\]
Reflect each original reference triangle to such a square across its hypotenuse. The $L^2$ and gradient norms grow by $\sqrt2$. Convert volume and energy by the chart bounds and sum, using that the fourth-power sum of nonnegative numbers is bounded by the square of their squared sum. This proves \eqref{eq:L4} by density.

The fourth-power term in \eqref{eq:sphere} now converges uniformly on the parameter domain by \eqref{eq:errorU} and \eqref{eq:L4}. For example, the difference of the squared norms in $L^2$ is at most the $L^4$ error times the sum of the $L^4$ norms. For the gradient truncation residual, use
\[
          \big||A|^2-|B|^2\big|\le |A-B|(|A|+|B|)
\]
and the $1$-Lipschitz property of the positive part. For \eqref{eq:bubbles}--\eqref{eq:energy} use \eqref{eq:erre}, the boundedness of the cubic functions, and Cauchy--Schwarz. Each fixed flat average in \eqref{eq:positive} has error at most $\sqrt{C/|Q'|}\,2B_0E_j$ on a refined triangle $Q'$. This estimate also permits increasing the refinement index for the average, for example by taking $j=3i+1$ at level $i$. Lemma~\ref{lem:min} bounds the remaining error to the minimum on retained data.

\subsection{The lifts and the matrix}

For a fixed $\tilde e$ between zero and $B_0^2$, the lift $\ell_Q(\tilde e)$ is obtained on $\phi_Q+Z$ by iterating \eqref{eq:linear} with $F=\tilde e\,v$ for the current iterate $v$. The contraction factor is at most $B_0^2r_0^2\le1/2$. The same holds on each finite trial space. Write
\[
       A_Q=\sqrt{D(\phi_Q)},\qquad
       J_Q=A_Q+r_0 B_0^2\|\phi_Q\|_2 .
\]
Starting at $\phi_Q$, the distance moved in the first step is at most $J_Q$ by the proof of Lemma~\ref{lem:error}. Every iterate, including the exact limit, therefore satisfies
\[
 \sqrt{D(v)}\le A_Q+2J_Q,\qquad
                    \|v\|_2\le\|\phi_Q\|_2+2r_0J_Q.
\]
Apply \eqref{eq:linearerr} with $p=\phi_Q$ and
$\|F\|_2\le B_0^2(\|\phi_Q\|_2+2r_0J_Q)$.
Calling its right side $H_{Q,j}$, the error after $j$ finite steps on refinement $j$ relative to the exact lift for the same $\tilde e$ is at most
\[
                            2H_{Q,j}+2^{1-j}J_Q .
\]

For the change from $e$ to $\widehat e_j$ put $z=\ell_Q(\widehat e_j)-\ell_Q(e)\in Z$. Subtract the lift equations and test with $z$. Coercivity and H\"older give
\begin{equation}\label{eq:liftchange}
         \tfrac12D(z)\le\|\widehat e_j-e\|_2\|\ell_Q(e)\|_4\|z\|_4 .
\end{equation}
The last factor is at most $4C^2(1+r_0)\sqrt{D(z)}$ by \eqref{eq:Z} and \eqref{eq:L4}. The other $L^4$ factor has an explicit bound from \eqref{eq:L4} and the preceding iterate estimates. Thus \eqref{eq:liftchange} gives energy error $O(2^{-j})$ uniformly in the parameters. Subtracting the entries in \eqref{eq:index} and using the same pairing estimates proves uniform entrywise convergence at this rate.

Every limit above can be written as its first approximant plus the sum of successive differences. The finite stages use only the reference coefficients, specified polynomial spaces, finite linear equations and integrals of elementary continuous functions on closed triangles of a common refinement. In particular ordinary Riemann sums suffice for defining each integral. This is a convergent description of the classification functions. Only the sharp value itself was claimed to use solely rational operations and finite polynomial tests for each approximant.

\begin{prop}\label{prop:compact}
The retained data on each triangulation form a compact set. The smooth members form a relatively open subset.
\end{prop}

\begin{proof}
The initial parameter space is compact. On the common reference triangulation the mean constraints are fixed. The finite linear systems have continuous coefficients in the parameters and positive definite matrices on the mean kernel. All integrals of their finite approximants are continuous by the chart formulas. The uniform estimates give continuity of the reconstructed fields in $H^1$ and of the truncated densities in $L^2$, using fixed flat norms, and continuity of the scalar tests and the entries of $\mathcal I_e$.

On the closed conditions \eqref{eq:sphere}--\eqref{eq:energy}, constants supply a negative direction for the form, hence also a negative eigenvalue for the matrix by the orthogonal splitting. Consequently \eqref{eq:index} is there equivalent to nonnegativity of the second smallest eigenvalue counted with multiplicity. This is closed. The sum of the squares of the equation residuals and of the negative part of the second eigenvalue is one continuous function whose zero set is precisely the retained parameter set. Finally the minima in Lemma~\ref{lem:min} are uniform limits on this compact set of continuous functions. This proves relative openness.
\end{proof}

\section{Testing isometry classes}\label{sec:iso}
\sectionmark{Isometry tests}

A retained parameter determines both $h$ and $e$. Two such parameters, possibly from different triangulations, represent the same metric up to isometry and scaling if and only if some hyperbolic isometry $A:(S_g,h_1)\to(S_g,h_2)$, of either orientation, satisfies
\begin{equation}\label{eq:iso}
                      \int_{S_g}(e_1-e_2\circ A)^2\,dv_{h_1}=0 .
\end{equation}
Indeed the area normalization fixes the scale. The regular points of the conical metric are distinguished by cone angle $2\pi$, and a zero of order $2l$ in Lemma~\ref{lem:zeros} has angle $2\pi(l+1)$. This follows directly by comparing length and radius in $|z|^{2l} b(z)|dz|^2$ with $b$ smooth positive. An isometry of the resulting length spaces takes regular sets to regular sets. There it is a smooth Riemannian isometry and hence conformal or anticonformal for the background conformal structures. Both the map and its inverse extend conformally or anticonformally across the isolated exceptional points by the removable singularity theorem in local coordinates. Uniqueness of the hyperbolic metric in the conformal class gives the claimed hyperbolic isometry. Conversely \eqref{eq:iso} gives pointwise equality of the continuous densities under this isometry, which suffices by \eqref{eq:output}.

Truncated densities from \eqref{eq:erre} can be used in \eqref{eq:iso}. Pullback by $A$ is isometric on the corresponding $L^2$ spaces, so the error for the square root of the integral is at most the sum of the two $L^2$ errors. Each approximating integral is piecewise continuous on the common subdivision cut by the two finite families of geodesic edges, by \eqref{eq:chart}. Overlapping segments can be counted just once and the values along these measure-zero sets do not affect the integral.

\subsection{A finite search for the isometries}

We give a construction that will also control isometries when the parameters vary. Fix a root triangle, a point in its interior and a spanning tree of the triangle adjacency graph for each of the two triangulations. Use the centroid in reference coordinates as the root point. Develop the faces along the tree in $\HH^2$. The face vectors can be chosen algebraically in the edge data. For example put the first vertex at $(1,0,0)$, the second on the positive first spatial axis and the third on the side with positive second spatial coordinate. Each subsequent triangle is continued across its shared edge. These choices use only square roots of positive quantities and arithmetic operations.

For admitted parameters these are selected face lifts in the universal covering. Their union $P_i$ is a compact fundamental region for the deck group $\Gamma_i$, with disjoint interiors of distinct translates. Shared edges that occur in addition to the chosen tree edges cause no problem. The side identifications give generators of $\Gamma_i$. Indeed a transverse path between interiors of translates can be chosen to avoid the vertices, and each crossing either stays in the same region or uses a side pairing. The orientation-preserving hyperbolic isometries of side pairing are determined algebraically by the endpoints of the paired directed edges.

Choose bounds $D_i$ for the diameters of $P_i$, for instance the number of triangles times the largest edge length. Write $o_i$ for the developed root. Each first side generator $\gamma$ satisfies $d(o_1,\gamma o_1)\le2D_1$ since the two regions meet. A lift $A$ of a possible isometry can be chosen with $Ao_1\in P_2$. Thus
\[
             d(o_2,A\gamma A^{-1}o_2)\le 2D_1+2D_2.
\]

\begin{lem}\label{lem:words}
Suppose every triangle of the second development has hyperbolic area at least $\alpha>0$. For $R'>0$, every $\gamma\in\Gamma_2$ with $d(o_2,\gamma o_2)\le R'$ is a word in the side generators and their inverses of length at most
\[
                 \left\lceil
                    \frac{2\pi(\cosh(R'+D_2+1)-1)}{\alpha}
                 \right\rceil .
\]
One bound can be chosen for the entire compact family of triangulations and parameters for a fixed $g$.
\end{lem}

\begin{proof}
Join the two points by a transverse path avoiding vertices inside the ball of radius $R'+1$ about $o_2$. The distinct lifted triangles met lie inside the ball enlarged by $D_2$. Their interiors are disjoint, so their number is bounded by the area ratio in the statement. Erase loops in the resulting adjacency path of lifted triangles. The new path goes between the same root triangles, and each adjacency costs at most one generator. The stabilizer of a lifted triangle is trivial, so the final group element is unchanged. For a uniform choice use $\alpha=1/(2C)$ from $J\ge1/C$ and $|{\mathcal T}|=1/2$. The edge lengths in \eqref{eq:geom} are less than one, so the maximum face count bounds the region diameters uniformly.
\end{proof}

Apply the lemma with $R'=2D_1+2D_2$. Enumerate possible images of all first side generators by the indicated finite word list. For each assignment solve the simultaneous conjugation equations in the Lorentz group preserving the chosen sheet of the hyperboloid, with $Ao_1\in P_2$. There is at most one solution per assignment. A map centralizing a cocompact hyperbolic surface group fixes the attracting and repelling points of every hyperbolic element. Two such elements with distinct axes supply at least three points at infinity, forcing the map to be the identity, even when orientation reversal is allowed. Such elements exist since a cocompact surface group of genus at least two is nonabelian and its nonidentity elements are hyperbolic.

Each solution conjugates $\Gamma_1$ into $\Gamma_2$. The inclusion is equality since the two groups have the same finite covolume $4\pi(g-1)$. Thus these are precisely the required candidates, possibly with repetitions from different lifts. The conjugation equations are finite algebraic conditions in their matrix entries. A larger integer word bound can be used throughout to avoid any rounding problem for the hyperbolic area expression. For example if $R',D_2$ are integral upper bounds, replace $2\pi\cosh(R'+D_2+1)$ by $8\cdot4^{R'+D_2+1}$. This completes the finite comparison in Theorem~\ref{thm:classification}.

\section{Semianalytic parameter sets}\label{sec:analytic}
\sectionmark{Analytic reduction}

The clipping operations in Section~\ref{sec:params} give a global reconstruction and explicit error bounds. They need not be analytic. On the retained data the equations without clipping have an analytic local reduction. We first prove this at the level of Sobolev spaces. In Section~\ref{sec:moving} we will address the separate issue of pointwise derivatives in varying surface charts.

A subset of Euclidean space is semianalytic if locally it can be described by a finite Boolean combination of analytic equalities and inequalities. We work near a retained point of one parameter set. Use the reference identifications to regard $W^{1,p}$ on all nearby surfaces as the same space as on the fixed smooth hyperbolic surface. The chart bounds justify these identifications, including equivalence of norms. In particular weak first derivatives agree with the reference description on the interiors of triangles.

\subsection{An analytic projection lemma}

Let $L_Q$ be bounded scalar linear functionals on each $W^{1,p}$ used below, represented by bounded densities, with functions $\psi_Q\in W^{1,\infty}$ satisfying $L_Q(\psi_{Q'})=\delta_{QQ'}$. For the first application these are the flat cell means and the functions $\phi_Q$. Suppose their common kernel in $H^1$ satisfies \eqref{eq:Z} with the stated $r_0$. Write
\[
                 Z_p=\{z\in W^{1,p}:L_Q(z)=0\text{ for all }Q\}.
\]
The subscript denotes an exponent, so $Z_2$ is the Hilbert space for the new constraints. Let $\xi$ range over an open subset of a finite-dimensional Euclidean space. Suppose that the energy coefficients and volume densities in fixed reference triangles depend real analytically on $\xi$ in $L^\infty$, and at the base parameter equal those of the fixed smooth surface. We denote the associated pairings by $D_\xi$ and volume by $dv_\xi$. They need not arise from a smooth metric for every nearby $\xi$.

\begin{lem}\label{lem:IFT}
Let $U$ be the map at the retained point. Locally about $U$, the equation
\begin{equation}\label{eq:analytic}
 \begin{split}
    u&=\sum_Q\psi_Q c_Q+y,\qquad y\in Z_4^q,\\
    D_\xi(u,z)&=\int |du|_\xi^2 u\cdot z\,dv_\xi
                                 \qquad(z\in Z_{4/3}^q)
 \end{split}
\end{equation}
has a unique nearby solution analytic in $(\xi,(c_Q))$ with values in $W^{1,4}$. Here $|du|_\xi^2 dv_\xi$ denotes the energy integrand, and the means at the base parameter are $L_Q(U)$.
\end{lem}

\begin{proof}
By the embeddings $W^{1,4}\subset L^\infty$ and $W^{1,4/3}\subset L^2$ on a compact surface, the equation defines a real analytic map to $(Z_{4/3}^q)^*$. In reference coordinates the nonlinear part is a continuous polynomial in $u$ and its first derivatives with coefficient the energy matrix. Its derivative in $y$ at the base point sends $w$ to
\begin{equation}\label{eq:deriv}
  z\longmapsto D(w,z)-
   \int\left(|dU|_h^2 w+2\langle dU,dw\rangle_h U\right)\cdot z\dv ,
\end{equation}
where the bracket sums over target coordinates. The perturbation of the energy pairing on $Z_2^q$ has norm at most $B_0^2r_0^2+2B_0 r_0<1/2$ by the assumed mean bound. Thus this derivative is coercive there, including for nonsymmetric pairings.

We check the exponents required for the implicit function theorem. Given a functional on $Z_{4/3}^q$, extend it to $W^{-1,4}$ by composing with subtraction of the means times $\psi_Q$. First solve on $Z_2^q$ by coercivity. On unrestricted $H^1$ tests the resulting weak Laplacian of $w$ equals the extended functional plus $L^2$ terms. Indeed the correction from the projection is a linear combination of the bounded densities representing $L_Q$, and the two lower-order terms in \eqref{eq:deriv} lie in $L^2$ since $U,dU$ are bounded. The inclusion $L^2\subset W^{-1,4}$ follows by duality from the above embedding. The elliptic $L^p$ estimate for the Laplacian on the fixed smooth closed surface gives $w\in W^{1,4}$.

For clarity, the last regularity step can also be seen by localization in a conformal coordinate. A $W^{-1,4}$ functional is locally a sum of an $L^4$ function and first derivatives of $L^4$ functions, by extension from the graph of $u\mapsto(u,\nabla u)$ in $L^{4/3}$. Localizing adds $L^2$ terms, which admit the same representation on a bounded disk. Convolution with a fundamental solution for the flat Laplacian gives gradient in $L^4$ by local integrability of the first derivative kernel and the Calder\'on--Zygmund bounds for its second derivatives \cite{Stein}. The remaining distribution is harmonic on a smaller disk. A finite cover proves the claimed regularity.

Smooth approximation followed by projection gives the equation on all the stated tests. Injectivity follows from the same coercivity, and the bounded inverse theorem gives the required isomorphism. Apply the analytic implicit function theorem.
\end{proof}

\begin{prop}\label{prop:analytic}
For each triangulation the full retained parameter set is compact semianalytic. Near every retained point, the reconstructed map on that set extends to a real analytic map on an open parameter neighborhood with values in $W^{1,4}$.
\end{prop}

\begin{proof}
Use the original means and take $\xi$ to be the edge data. By \eqref{eq:chart} the coefficients extend real analytically in these data, with values in $L^\infty$ on the fixed triangles, in an open neighborhood of the base point. The angle conditions need only hold on the admissible locus. The strictly positive denominators are uniformly separated from zero locally, giving the asserted analytic dependence in norm.

Every nearby retained map lies on the branch in Lemma~\ref{lem:IFT}. Indeed it solves the full equation and its prescribed means are its parameters. By Proposition~\ref{prop:compact} and its proof these maps converge in $H^1$ as their parameters approach the base point. Their values and first derivatives are uniformly bounded in reference coordinates by \eqref{eq:sphere} and the coefficient bounds. Interpolation gives convergence also in $W^{1,4}$.

On this analytic branch impose the admissibility conditions and the sphere equation of \eqref{eq:sphere}, together with \eqref{eq:bubbles}--\eqref{eq:index} using the \emph{unclipped} density $|du|_h^2$. These are locally finite real analytic tests. In detail the density is analytic into $L^2$ and the sphere residual is polynomial in the fields and analytic coefficients. The form on $Z$ remains coercive on a sufficiently small neighborhood by \eqref{eq:L4} and \eqref{eq:coerc}. Its inverse depends analytically by the local Neumann series, hence the lift matrix is analytic. Inertia conditions are semialgebraic in the entries of a real symmetric matrix, for example by orthogonal diagonalization and elimination.

Conversely a parameter passing these local tests has a sphere-valued $W^{1,4}$ solution of the full harmonic equation. Its right side belongs to $L^2$, so it belongs to $H^2$. Its first derivatives then belong to every finite $L^p$, giving $W^{2,p}$ for every finite $p>1$ and subsequently smoothness. The index and energy argument of Proposition~\ref{prop:answer} makes the associated metric maximizing. Corollary~\ref{cor:stop} and Proposition~\ref{prop:density} now give $|du|_h^2\le B_0^2$. This solution also satisfies the clipped fixed point equation and hence is the reconstruction. This proves the equivalence of the local analytic description with the original tests. Compactness from Proposition~\ref{prop:compact} completes the proof.
\end{proof}

\section{Analyticity at moving points}\label{sec:moving}
\sectionmark{Moving points}

To decide whether a cone occurs, one must allow a point to move on the surface while its metric changes. The $W^{1,4}$ dependence from Proposition~\ref{prop:analytic} permits evaluation of values at a fixed point. It does not directly give analytic evaluation of gradients, nor does it address the change of smooth coordinates across edges. We prove the additional regularity on the retained set.

\begin{thm}\label{thm:joint}
Near a retained parameter and any point of the surface there are local hyperbolic developments in which the map $U$ on retained data is the restriction of a jointly real analytic function of the parameters and of the two developed coordinates. This holds at vertices and edges as well as in face interiors. Consequently, on each closed reference triangle the map and its density have local real analytic extensions in the parameters and triangle coordinates at every retained pair.
\end{thm}

\begin{proof}
Write $\xi$ for the edge data, $a$ for the vectors of means, and use a superscript $0$ for the fixed base parameter. We identify all triangulations by the reference coordinates as before. There are three steps.

\smallskip
\noindent\emph{A development on a small disk.}
Choose a neighborhood of the given point involving only the incident faces. If the point lies inside a face this needs just one chart. Across an edge develop two faces by reflection. At a vertex develop its consecutive faces around it, leaving one edge as the final seam. For admitted parameters the angle sum condition makes the two developments agree there. Each individual formula extends analytically in the edge variables off the admissible set, whether or not the formulas then agree on the seam.

Use smooth analytic planar coordinates in the hyperbolic plane, for instance Poincar\'e coordinates, chosen to map the base point to zero. By \eqref{eq:chart} and the finite development construction, each sector map is analytic in the edge variables and the original planar coordinates, up to its edges. At the base use a disk $\mathcal D$ centered at zero strictly inside the developed neighborhood. Write $x$ for this fixed smooth coordinate. In this coordinate the neighboring developments are denoted by $X_\xi(x)$, with $X_{\xi^0}(x)=x$. Each formula is close to the identity in $C^1$ on its closed sector when the edge data are close. For admissible $\xi$ the map is continuous on the whole disk and $X_\xi-\operatorname{id}$ has Lipschitz constant tending to zero. Indeed the continuous piecewise smooth difference has the indicated weak differential bound on the disk, which is convex. In particular the development is injective on the disk for all such $\xi$ near the base point.

\smallskip
\noindent\emph{Moving the evaluation point while preserving fixed linear data.}
Shrink $\mathcal D$ so that its closure meets less than one quarter of the flat area of each cell. There are only finitely many cells and each has positive flat area. For every cell choose a nonnegative smooth function $\rho_Q$ compactly supported in its interior outside $\overline{\mathcal D}$, with
\[
                  \int_Q\rho_Q\dx=1,\qquad
                       \rho_Q\le2/|Q|.
\]
These integrals are in the flat coordinates of that cell. Such a function is obtained by smoothing a cutoff supported on a subset of area greater than $|Q|/2$ and normalizing. Take
\[
           L_Q(v)=\int_Q\rho_Q v\dx,\qquad
           \psi_Q=\rho_Q\bigg/\int_Q\rho_Q^2\dx .
\]
Extend these functions by zero. They meet the duality conditions of Lemma~\ref{lem:IFT}. If $L_Q(v)=0$ then
\[
      |Q|^{1/2}|v_Q|\le\sqrt2\,\|v-v_Q\|_{L^2(Q,\mathrm{flat})}.
\]
Use orthogonality to the flat mean in $L^2(Q)$ and \eqref{eq:mean}. Summing and converting the norms gives the kernel bound $\|v\|_2\le3\sqrt3(C/m_0)\sqrt{D(v)}$, within \eqref{eq:B0}.

Let $\chi$ be a fixed smooth cutoff equal to one near the center and zero near the boundary of $\mathcal D$. For small $\tau\in\R^2$ put
\begin{equation}\label{eq:move}
       Y_{\xi,\tau}(x)=(1-\chi(x))X_\xi(x)+\chi(x)(x+\tau).
\end{equation}
On admitted parameters this is the developed coordinate of a bi-Lipschitz identification $F_{\xi,\tau}$ from the base surface to the neighboring surface which agrees with the reference identification outside $\mathcal D$. Indeed $Y_{\xi,\tau}$ differs from the identity by a function of Lipschitz norm tending to zero. It is injective and has the same boundary values as $X_\xi$. The bounded Jordan domains they parametrize coincide. In the common reference identification the local map is $X_\xi^{-1}\circ Y_{\xi,\tau}$. It converges to the identity in the uniform and $W^{1,\infty}$ norms. The latter follows from the small Lipschitz constants of both differences from the identity and the inverse bound.

Pull back the metric by $F_{\xi,\tau}$. On $\mathcal D$ its formula is the hyperbolic plane metric pulled back by $Y_{\xi,\tau}$, and elsewhere it is the original reference formula. The energy matrix and volume density depend real analytically on $(\xi,\tau)$ in $L^\infty$ on the fixed pieces. In fact \eqref{eq:move} and its first derivatives are analytic in these parameters with uniform bounds on each closed sector, and the metric formulas use analytic functions with nonsingular denominators on a compact neighborhood. The fixed cutoff need only be smooth in $x$. These coefficient formulas still define analytic $L^\infty$ families off the angle conditions by working sector by sector. At the base $(\xi^0,0)$ the metric is the fixed smooth one.

\smallskip
\noindent\emph{An analytic family with the new means.}
Use the analytic extension of the original $U(\xi,a)$ in Proposition~\ref{prop:analytic} to prescribe new means $c_Q(\xi,a)=L_Q(U(\xi,a))$. These are analytic. For every nearby retained parameter they are exactly the means of $U(\xi,a)\circ F_{\xi,\tau}$ for all small $\tau$, because the supports of the new functionals are outside $\mathcal D$. The full weak harmonic equation is invariant under this pullback with the pulled-back metric. Thus the pulled-back field solves \eqref{eq:analytic} for the new means and coefficients.

It lies in the uniqueness neighborhood of Lemma~\ref{lem:IFT} as $(\xi,a,\tau)$ approaches the base along retained parameters. To see this, composition by the identifications is uniformly bounded on $W^{1,4}$ by change of variables and the bi-Lipschitz estimates. For the base field the compositions converge in $W^{1,4}$ by smoothness and convergence of the identifications to the identity. The difference from the base field before composition tends to zero in $W^{1,4}$ by Proposition~\ref{prop:analytic}. This proves the required convergence.

The pulled-back map therefore equals the restriction of the new analytic branch, in the parameter variables $(\xi,a,\tau)$ with values in $W^{1,4}$. Evaluation at $x=0$ is a continuous linear functional on that space. By \eqref{eq:move} the resulting analytic function is precisely $U$ at developed coordinate $\tau$ for retained data. This proves joint analyticity in the asserted sense. Differentiating in $\tau$ gives the same conclusion for all spatial derivatives and for $e$. Composing with each analytic face development gives the last assertion up to the closed face, without requiring that the reference parametrizations agree differentiably across its edges.
\end{proof}

\section{The geometry of the classification}\label{sec:geometry}
\sectionmark{Geometry of the classification}

We use globally subanalytic in its equivalent sense of definability in the real field expanded by restricted analytic functions, with real parameters allowed. Restricted analytic functions agree on a compact box with functions analytic on a neighborhood of the box, and are set to zero outside. We use the closure of this class under Boolean operations and projection, the uniform bound on the number of connected components of fibers, and compatible triangulation. See van den Dries and Miller \cite[Sections~2--4, especially 4.4 and 4.10]{vDM}. For the underlying semianalytic triangulation theorem see \cite{Loj}. These results are used to describe the structure of the answer. They are not needed for the rational series.

Encode the finite list of compact parameter sets in one Euclidean space by a label and zero padding, and call their retained union $\mathcal P$. By Proposition~\ref{prop:analytic} and compactness it is globally subanalytic. Indeed finitely many sufficiently small closed boxes cover it, and on each one the analytic conditions extend to a neighborhood. Similarly Theorem~\ref{thm:joint} and compactness show that evaluation of $e$ on each closed reference face over the retained parameters is globally subanalytic, as is evaluation of any fixed finite number of spatial derivatives. When discussing zeros, the same statement holds for the derivatives in developed coordinates by the proof of that theorem.

\begin{prop}\label{prop:strata}
There are only finitely many possibilities for the first eigenvalue multiplicity and for the multiset of cone orders of the maximizing metrics in a fixed genus. The corresponding subsets of $\mathcal P$, including the smooth locus, are globally subanalytic.
\end{prop}

\begin{proof}
The lift matrices depend analytically on the local branches of Proposition~\ref{prop:analytic}. The nullity is given by ranks of these finite matrices, so Proposition~\ref{prop:answer} gives the assertion on multiplicity. The incidence of a parameter and a zero of $e$ is globally subanalytic in the reference faces. Count points only once by taking the disjoint relative interiors of the faces, edges and vertices, using an incident chart for each lower-dimensional simplex. All fibers are finite by Lemma~\ref{lem:zeros}. The uniform fiber bound therefore bounds the number of zeros.

Their orders are also uniformly bounded. Otherwise there would be a sequence of retained pairs consisting of a parameter and a point, with orders tending to infinity. Pass to a convergent subsequence in one closed reference face. In a moving development about the limit, all spatial derivatives of $e$ at the limiting pair would vanish by Theorem~\ref{thm:joint}. This contradicts the finite order in Lemma~\ref{lem:zeros}. For each remaining order, the vanishing of derivatives through the preceding order and nonvanishing of some derivative at that order are globally subanalytic conditions on the incidence. Counts are expressed by finitely many quantifiers over distinct points. The empty multiset gives the smooth locus.
\end{proof}

\begin{prop}\label{prop:relation}
The relation on $\mathcal P$ of representing isometric area-one metrics is closed and globally subanalytic.
\end{prop}

\begin{proof}
Work with a fixed pair of triangulations. Use the uniform generator image lists of Lemma~\ref{lem:words}. In the developments of Section~\ref{sec:iso}, the equations specifying a candidate matrix $A$, including $Ao_1\in P_2$, are semialgebraic. This includes the designation of the future sheet of the hyperboloid, and the point-in-region condition is a finite disjunction over the closed developed faces of $P_2$. The coefficients depend continuously on the edge variables.

We describe a pointwise comparison equivalent to \eqref{eq:iso}. For $x$ in any closed face of $P_1$, its image $Ax$ lies within distance $D_1+D_2$ of $o_2$. If $Ax=\gamma y$ for $y\in P_2$, then $d(o_2,\gamma o_2)\le D_1+2D_2$. By Lemma~\ref{lem:words}, a uniform finite list of words suffices for all such $\gamma$. For every $x$ in every face of $P_1$, require some face of $P_2$, a point $y$ in that face and a word on this list with
\[
                        Ax=\gamma y,\qquad e_1(x)=e_2(y).
\]
Here the densities are read from their reference faces by the developments. The point equations in the hyperboloid are algebraic and the density values are globally subanalytic by Theorem~\ref{thm:joint}. The universal quantifier on $x$ and the existential quantifiers for $y$ and $A$ preserve definability. This proves global subanalyticity without taking an integral of a parameter-dependent analytic function.

For closedness take a convergent sequence of pairs in the relation. Pass to a subsequence with fixed generator image words for their conjugators. The matrices $A$ stay in a compact set because $o_1$ and its image vary in compact subsets of $\HH^2$. Explicitly, one can move the reference origin to either point by a continuously chosen Lorentz boost, and the stabilizer of the origin is compact. After passage to a subsequence the limit satisfies the same conjugation equations and root condition. It therefore induces an isometry of the limiting hyperbolic surfaces. Fixing any reference point of the first triangulation, pass further to a subsequence with one word and second face witnessing the point comparison and a convergent second reference point. Continuity of the density evaluations on closed faces implies equality at the limiting pair. This argument applies at each point with the same limiting $A$, and proves closedness.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:classification}]
All formulas and the finite comparison have been proved above. It remains to show that the repetitions can be removed in the stated geometric sense. Fix the lexicographic order on the real coordinates encoding $\mathcal P$, starting with the list label. By Proposition~\ref{prop:relation} each equivalence class is a nonempty compact set. Successively minimizing each coordinate over the compact set remaining from the preceding minima gives a unique lexicographically least member. The subset of these members is globally subanalytic. It is defined by excluding parameters for which there exists a strictly smaller equivalent parameter.

Apply compatible triangulation to $\mathcal P$, this subset, and the finitely many strata of Proposition~\ref{prop:strata}, separating also the list labels. This gives a finite simplicial complex and a homeomorphism taking the chosen representatives to a union of relatively open simplices, with both the first multiplicity and the orders constant on each. Compactness gives a finite polyhedron for the full space before repetitions are removed. The selected subset need not be closed. In particular the representative selection is not asserted to be continuous on the quotient.
\end{proof}

The classification separates the analytic problem of testing a candidate from the structural question of how many different kinds of parameters can occur. For a fixed genus the formulas specify both the energy value and a reconstruction with no unknown function parameters. The finiteness theorem concerns the geometry of the solution set of these equations. It leaves open the identification of the resulting families by more direct geometric constructions.

\end{document}